\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=26mm]{geometry}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\usepackage{needspace}
\hypersetup{pdftitle={Exact return laws for two-rotation ants on groups: coset growth, central covers, and Fibonacci recurrences},pdfauthor={T. daesaka},pdfsubject={Exact odometers and return laws for independent-frame ants},pdfkeywords={rotor walk, group, hyperbolic tessellation, Fibonacci numbers, central extension}}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\Fib}{Fib}

\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\title{\bfseries Exact return laws for two-rotation ants on groups:\\
coset growth, central covers, and Fibonacci recurrences}
\author{T. daesaka}
\date{January 2, 2027}
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
A two-colour ant on a group reads and flips the colour of its current group element, then right-multiplies by one of two fixed generators according to the old colour. Unlike a position-coloured Langton ant, distinct frames have independent colours. For finite-order generators we obtain a closed formula for the odometer at every positive return to the identity, valid for finite and infinite groups. Its value on a group element is the sum of two truncated distance functions on the bipartite incidence multigraph of the generators' cyclic cosets. Consequently the all-white walk visits every element of the generated subgroup infinitely often; on an infinite subgroup the read word cannot be eventually periodic. Recurrence and nonperiodicity also persist under arbitrary finite initial colour defects, by a capped version of the same odometer bound. For discrete subgroups of \(\PSU(1,1)\) associated with regular hyperbolic square tessellations, we derive the all-order identity-return recurrence
\(R_n=(q-2)R_{n-1}-R_{n-2}+q(2n-1)\), for every integer \(q\ge5\).
With appropriate lifts to \(\SU(1,1)\), the return times are \(2R_n-q\) when \(q\) is odd and \(n\) is even, and \(2R_n\) otherwise.
For the vertex-frame model on the \(\{4,6\}\) tessellation we determine all identity returns and all intervening position returns; the latter involve exact Fibonacci numbers. The results follow from a last-exit argument and Coxeter growth and descent identities, not from extrapolation of finite trajectories. Exact-arithmetic calculations provide complementary finite checks.
\end{abstract}

\section{Introduction}
Langton's ant \cite{langton} is a deterministic walker coupled to a two-colour field. Its ordinary planar rule colours positions rather than oriented frames, and its computational behaviour can be highly nontrivial \cite{gajardo}. The model studied here retains the colour-flip mechanism but changes the state space: the ant is located at an element of a group, and colour is stored on that element. Two right multiplications implement the two possible moves. In a tessellation interpretation, two distinct frames at the same geometric position need not have the same colour.

This formulation is also a rotor walk with two outgoing labelled arcs at each state. The rotor-walk framework and its relation to Markov chains are well established \cite{holroydpropp}. Recurrent initial configurations, exact visitation counts for certain configurations on lattices, and invariance of recurrence under finite changes have been studied for undirected graphs \cite{angelholroyd}; range and recurrence questions have also been investigated on directed Eulerian graphs \cite{range}. Our directed state graph is special because its arcs decompose into two families of finite permutation cycles. We exploit this decomposition rather than assume a reversible random walk. In particular, recurrence is not inferred merely from the fact that the underlying directed graph is Eulerian.

The general excursion bounds for Eulerian rotor walks in \cite{range} and the finite-change recurrence theorem for undirected rotor walks in \cite{angelholroyd} give important context. Our departure-count proof uses the special two-finite-cycle decomposition to give equality at \emph{each} return (not only a bound after a complete degree-two rotor excursion), as well as an explicit finite-defect return bound. The use of symbolic ant dynamics on graph families is also established in \cite{symbolic}. 

The earlier neighborhood-flip model \cite{daesaka2026} studies escaping periodic read words, compact recurrence and inverse inference when translated neighborhoods can overlap. The present paper treats independent colors on individual group elements, or equivalently sufficiently small neighborhoods in discrete subgroups (Section~\ref{sec:continuous}). Its new results relative to that paper are the all-return odometer, quantitative finite-defect bound, central-cover parity correction and exact intermediate position returns. In particular, these recurrence results do not contradict escaping periodic read words in the earlier overlapping-neighborhood model.

The central result is a distance formula for the complete odometer at each return to the identity. It reduces the dynamics to growth in a second graph, whose vertices represent cycles and whose edges represent the states. This gives an explicit link between return statistics and the geometry of the generated group. In applications to the hyperbolic plane, growth series of regular tessellations are known \cite{bartholdi}; the point here is to convert them into exact dynamical return laws. The classical geometric and combinatorial facts about Coxeter systems used below are standard \cite{davis,bjorner}.

The three main applications are:
\begin{enumerate}
\item an exact return law at every order for an independent-frame ant on any group generated by two finite-order elements, including stability of recurrence under finite colour defects;
\item the full sequence of frame returns in the \(\{4,q\}\) incidence graphs, together with an explicit parity correction in the central double cover \(\SU(1,1)\to\PSU(1,1)\);
\item a finer result for the vertex-frame model on \(\{4,6\}\): all returns to the initial geometric position, including those at a nonidentity frame.
\end{enumerate}
The recurrence assertions do not apply to a colour field shared by all frames at a geometric cell. They also make no claim about arbitrary dense generating pairs in a continuous group. Section~\ref{sec:continuous} explains the precise relation to sufficiently small neighbourhood-flip models on discrete subgroups.

\section{The incidence graph and exact odometer}\label{sec:general}
\subsection{Dynamics and graph construction}
Let \(\Gamma=\langle A,B\rangle\) be an abstract group; assume that both \(A\) and \(B\) have finite order, denoted \(m_A,m_B\), respectively. The identity is denoted by \(1\). For a colour field \(C_t:\Gamma\to\{0,1\}\) and state \(g_t\in\Gamma\), the rule is
\begin{equation}\label{eq:rule}
 b_t=C_t(g_t),\qquad
 C_{t+1}(g)=C_t(g)+\ind{g=g_t}\pmod 2,\qquad
 g_{t+1}=\begin{cases}g_t A,&b_t=0,\\g_t B,&b_t=1.\end{cases}
\end{equation}
Unless otherwise stated \(g_0=1\) and \(C_0\equiv0\).
At each state the successive departing arcs are labelled \(A,B,A,B,\ldots\).
Self maps and parallel arcs are allowed, and arcs are counted with their labels even if their endpoints coincide. The directed graph is strongly connected because inverse generators can be written as nonnegative powers.

Let \(X\) be the bipartite multigraph with tagged vertex classes
\[
 V_A=\Gamma/\langle A\rangle,\qquad
 V_B=\Gamma/\langle B\rangle.
\]
Here \(\Gamma/\langle A\rangle\) consists of left cosets \(g\langle A\rangle\), and similarly for \(B\). For each \(g\in\Gamma\), an edge \(e_g\) joins
\(a(g)=g\langle A\rangle\) in \(V_A\) to \(b(g)=g\langle B\rangle\) in \(V_B\).
We keep parallel edges distinct. Thus \(\deg(a)=m_A\), \(\deg(b)=m_B\), with edge multiplicity counted. The graph is connected and locally finite. Right multiplication by \(A\) (respectively \(B\)) acts cyclically on the edges incident to each \(A\)-vertex (respectively \(B\)-vertex). The ant is therefore a walk on \emph{edges} of \(X\), choosing one endpoint's cyclic successor by the colour of the edge.

Write \(c_A=a(1)\), \(c_B=b(1)\), with \(e_1\) the distinguished edge. For \(n\ge1\), denote by \(T_n\) the time of the \(n\)-th positive return to \(1\), if it exists; \(T_0=0\). Every positive time at which \(g_t=1\) counts as a return, including consecutive identity states. The odometer \(u_t(g)\) counts departures from \(g\) at times \(0,\ldots,t-1\).

\subsection{The main theorem}
\begin{theorem}[Exact return odometer]\label{thm:odo}
For every \(n\ge1\), let
\begin{equation}\label{eq:Ln}
 c_n=\begin{cases}c_A,&n\text{ odd},\\c_B,&n\text{ even},\end{cases}
 \qquad
 L_n(v)=\pos{\left\lfloor\frac{n+1-d_X(c_n,v)}{2}\right\rfloor}.
\end{equation}
Starting with the all-white field, \(T_n\) exists and is finite for every \(n\).
At time \(T_n\) the numbers of departures from \(g\) of labels \(A,B\) are exactly
\begin{equation}\label{eq:split}
 N_{n,A}(g)=L_n(a(g)),\qquad N_{n,B}(g)=L_n(b(g)).
\end{equation}
Consequently
\begin{equation}\label{eq:odo}
 u_{T_n}(g)=L_n(a(g))+L_n(b(g)),\qquad
 \boxed{T_n=\sum_{v\in V(X)}\deg(v)L_n(v).}
\end{equation}
Every \(g\in\Gamma\) is visited infinitely often.
\end{theorem}

\begin{proof}
Fix \(n\). The right-hand sides of \eqref{eq:split} specify a finite plan of departures because \(L_n\) is supported on the ball of radius \(n-1\) about \(c_n\). Write \(U(g)=L_n(a(g))+L_n(b(g))\). We first establish three properties of the plan.

\emph{Stack legality.} Adjacent vertices of the bipartite graph have distances from \(c_n\) differing by exactly one. If \(n\) is odd, \(c_n\in V_A\); the distance to the \(A\)-endpoint is even and to the \(B\)-endpoint odd. If \(n\) is even the parities are reversed. Substitution in \eqref{eq:Ln}, with truncation at zero, gives in both cases
\[
 L_n(a(g))-L_n(b(g))\in\{0,1\}.
\]
Thus \eqref{eq:split} describes precisely the first \(U(g)\) letters of the alternating departure stack at \(g\). At the distinguished edge \(U(1)=n\).

\emph{Balance.} On any cyclic coset, all its edges have the same planned number of departures using that coset. Each cyclic successor is a permutation. Therefore for each \(g\) the total planned arrivals equal \(U(g)\), including multiplicities for self maps and coincident arcs.

\emph{Last-exit paths.} For any \(g\) with \(U(g)>0\), the final planned departure is the rotation about the endpoint of \(e_g\) nearer to \(c_n\). To see this, when the two endpoint heights are equal and nonzero the final letter is \(B\), and the parity calculation above identifies the nearer endpoint as \(B\). When the \(A\)-height exceeds the \(B\)-height by one, the final letter is \(A\) and its endpoint is nearer. The nearer endpoint always has positive height. Following final planned departures cannot increase the distance of the nearer endpoint. If it is at distance \(d>0\), the cyclic rotation at that endpoint must reach an incident edge leading to distance \(d-1\), unless the distance has already decreased. Since the endpoint has finite degree, this takes finitely many rotations. Repeating the argument reaches an edge incident to \(c_n\). Its rotation remains at \(c_n\), and the finite cycle contains \(e_1\). Thus every final-departure path reaches the distinguished edge.

Now run the actual walk, stopping at the \(n\)-th positive return, if reached. Before this stop, suppose a state is about to make the first departure exceeding the plan. At any state other than \(1\), such a departure requires at least \(U(g)+1\) arrivals, which is impossible because so far all arcs have been used at most their planned multiplicities and the plan is balanced. At \(1\), the first excess departure would occur after \(n\) departures and upon the \(n\)-th return, so the walk would already have stopped. The total planned departures are finite; an infinite walk without the desired return would necessarily exceed the plan. Hence the stop occurs, with actual odometer \(u\le U\).

At the stop the actual path is closed. The unused tail of every stack, up to the planned number of departures, forms a balanced directed multigraph, because both the plan and the actual path are balanced. At \(1\) the unused tail is empty. If any other state has a nonempty unused tail, its final planned arc is unused, and the head of this arc has an unused outgoing arc by balance. Iterating final arcs would produce a path in the unused part reaching \(1\), contrary to that vertex's empty tail. Thus \(u=U\) at every state, giving both the split and total counts.

Finally, for any fixed vertex of \(X\), its distances from \(c_A\) and \(c_B\) are finite. Formula \eqref{eq:Ln} therefore tends to infinity as \(n\to\infty\); \eqref{eq:odo} implies infinite visits to every group element.
\end{proof}

\begin{remark}
The proof uses only the finite cycles of two permutations of a countable state set, not the group operation itself. In this formulation one restricts to the orbit of the initial state under the two permutations and their inverses. The same incidence multigraph and formulas apply, with degrees allowed to vary. The group-specific input enters later, through identification and growth of the incidence graph.
\end{remark}

\begin{corollary}[No terminal read period]\label{cor:nonperiod}
If \(\Gamma\) is infinite, the all-white read word \((b_t)_{t\ge0}\) is not eventually periodic.
\end{corollary}
\begin{proof}
Suppose the word is periodic after some time, with period \(p\). Let \(P\) be the product of the \(p\) labelled generators in the repeated block, and let \(Q_i\) be the product of its first \(i\) generators (\(0\le i<p\)). At the \(i\)-th phase of block \(j\) the position has the form \(g_*P^jQ_i\). If \(P\) has finite order, only a finite set is visited in the tail, contradicting infinite visits to all of \(\Gamma\). Otherwise each fixed state occurs at most once at each phase, contradicting infinite visits to the identity. In either case the assumption is impossible.
\end{proof}

\subsection{Finite initial colour defects}\label{sec:defects}
The exact odometer in Theorem~\ref{thm:odo} is an all-white result. Its upper-bound part can nevertheless be modified to establish recurrence in the presence of any finite initial set of black states.
\begin{theorem}[Finite-defect recurrence]\label{thm:defect}
Let \(K\subset\Gamma\) be finite, and start at the identity with \(C_0=\ind{g\in K}\).
Then every state is visited infinitely often, regardless of \(K\). In an infinite group the read word is not eventually periodic.
More precisely, put
\[
 D=\max\big(\{1\}\cup\{d_X(c_B,v):\ v\in\{a(g),b(g)\},\ g\in K\}\big).
\]
For any \(M\ge1\) and any even \(n\ge 2M+D-1\) with \(n\ge2M\), the perturbed \(2M\)-th return time satisfies
\begin{equation}\label{eq:defectbound}
 T^{K}_{2M}\ \le\ \sum_v\deg(v)\min\{M,L_n(v)\}\ \le\ T_n.
\end{equation}
\end{theorem}
\begin{proof}
Set \(H(v)=\min\{M,L_n(v)\}\), where the even index \(n\) fixes the centre \(c_B\).
For each \(g\in K\), both endpoints of \(e_g\) are at distance at most \(D\) from \(c_B\). By the choice of \(n\), \(L_n\ge M\) at both endpoints, so \(H(a(g))=H(b(g))=M\). The same holds at the identity edge. At any other edge the difference \(H(a)-H(b)\) is still zero or one, since capping both original heights by the same integer preserves this property. On a black edge the two equal multiplicities are legal for the stack \(B,A,B,A,\ldots\), while on a white edge the difference zero or one is legal for the stack \(A,B,A,B,\ldots\).

The capped plan is finite and balanced, for the same cycle-permutation reason as in Theorem~\ref{thm:odo}. Its planned number of departures at the identity is \(2M\). The first-excess argument of that theorem applies, with no last-exit claim needed: the \(2M\)-th return must occur before the plan is exceeded, proving \eqref{eq:defectbound}. As \(M\) is arbitrary, the identity is visited infinitely often. At each such infinitely visited state both outgoing arcs are used infinitely often; by strong connectivity this property propagates to every state. Corollary~\ref{cor:nonperiod}'s argument now applies unchanged.
\end{proof}
No exact perturbed return formula is asserted. This result concerns general strongly connected two-cycle state graphs of the present form; it does not require applying an undirected recurrence theorem to a directed graph.

\section{Growth as a dynamical observable}\label{sec:growth}
In the all-white case \(L_{n-2}\) has the same centre as \(L_n\). Taking differences in \eqref{eq:odo} gives a useful identity, with \(L_0=0\):
\begin{equation}\label{eq:ball}
 \boxed{T_n-T_{n-2}=\sum_{d_X(c_n,v)\le n-1}\deg(v)},\qquad n\ge2.
\end{equation}
Indeed the two truncated heights differ by one exactly on this ball. Thus alternate return differences determine degree-weighted ball volumes. In a \(k\)-regular graph with equal sphere counts about both distinguished endpoints (in particular a vertex-transitive graph), define
\[
 s_d=\#\{v:d_X(c_A,v)=d\},\qquad \mathcal S(z)=\sum_{d\ge0}s_d z^d.
\]
Formula \eqref{eq:odo} becomes
\begin{equation}\label{eq:gens}
 T_n=k\sum_{d=0}^{n-1}\left\lfloor\frac{n+1-d}{2}\right\rfloor s_d,
 \qquad
 \sum_{n\ge1}T_n z^n=\frac{kz\mathcal S(z)}{(1-z)(1-z^2)}.
\end{equation}
The generating function follows from summing the weights \(1,1,2,2,\ldots\) for fixed \(d\). Conversely the growth series can be recovered from the return series by multiplying by \((1-z)(1-z^2)/(kz)\). This is an exact inverse observable for the sphere counts, not an assertion that sphere counts determine the whole graph or group.

If \(s_d\) has exponential growth rate \(\lambda>1\) with \(s_d\asymp\lambda^d\), then \(T_n\asymp\lambda^n\), by \eqref{eq:gens}. Here \(f_n\asymp h_n\) means the ratio is bounded above and below by positive constants for large \(n\). The same identity gives polynomial growth of order \(n^{h+1}\) if ball volumes grow as \(n^h\) with \(h>0\), using the sum of alternate differences \eqref{eq:ball}. These results concern the growth of return times in the return index, not physical-time diffusion.

\section{Hyperbolic tessellations in \texorpdfstring{\(\PSU(1,1)\)}{PSU(1,1)}}\label{sec:hyper}
\subsection{From a triangle group to the incidence graph}
Consider the regular hyperbolic tessellation \(\{p,k\}\), with \(p\) sides per face and \(k\) faces at each vertex; assume that \(p\) is even and \((p-2)(k-2)>4\). Let \(r\) be the positive rotation by \(2\pi/p\) about a reference face centre and \(h\) the half-turn about the midpoint of a reference edge of that face. Regard both as hyperbolic isometries in \(\PSU(1,1)\), with composition acting from right to left. The usual orientation-preserving tessellation group is \(\Delta=\langle r,h\rangle\); the triangle-group presentation is given by the reflection construction \cite{davis}. Put
\begin{equation}\label{eq:ab}
 A_0=rh,\qquad B_0=r^{-1}h.
\end{equation}
Their fixed points are the two endpoints of the reference edge, and they rotate by angles of magnitude \(2\pi/k\) in opposite directions. For example \(h A_0^{-1}h^{-1}=B_0\), so the rotations are inverse-conjugate. Both have order \(k\). Set \(\bar\Gamma=\langle A_0,B_0\rangle\).

\begin{lemma}\label{lem:incidence}
The incidence multigraph of \((\bar\Gamma,A_0,B_0)\) is isomorphic to the vertex-edge graph of \(\{p,k\}\).
\end{lemma}
\begin{proof}
Because every face has even length, vertices admit a bipartition. One way to see this is that any finite simple circuit in the plane encloses finitely many faces, and its length has the parity of the sum of their lengths; all circuits therefore have even length. The rotation \(r\) and half-turn \(h\) exchange the two vertex classes, whereas \(A_0,B_0\) preserve them. Moreover \(A_0B_0^{-1}=r^2\), so \(\bar\Gamma=\langle rh,r^2\rangle\); conjugation by \(r\) sends \(rh\) to \(r^2(rh)^{-1}\). Hence \(\bar\Gamma\) is normal in \(\Delta\), and the quotient is generated by the common image of \(r,h\) of order at most two. It is exactly two since \(r\) exchanges vertex classes. Thus \(\bar\Gamma\) is the type-preserving orientation-preserving group.

The orientation-preserving tessellation group acts transitively and freely on directed edges: transitivity follows from the regular reflection construction, and an orientation-preserving hyperbolic isometry fixing two distinct interior points is the identity. Orient each edge by its vertex classes, and obtain a simply transitive action of \(\bar\Gamma\) on the resulting directed (equivalently undirected) edges. The stabilizers of the two base endpoints in \(\bar\Gamma\) are precisely \(\langle A_0\rangle\) and \(\langle B_0\rangle\), since all rotations about each endpoint preserving the tessellation are generated by the one-step rotation of order \(k\). Therefore the two left-coset classes correspond to the two vertex classes, and each group element corresponds to exactly one edge joining the corresponding vertices. This is the asserted isomorphism.
\end{proof}
The group is a discrete infinite subgroup of \(\PSU(1,1)\); the relevant frame state space is its orbit of the base edge, rather than the whole continuous group.

\subsection{The growth series for the two graphs}
We need \(\{4,q\}\), \(q\ge5\), and \(\{6,4\}\). Their dual tessellations are fundamental-domain tessellations of Coxeter polygon reflection groups: respectively a right-angled \(q\)-gon and a quadrilateral with angles \(\pi/3\). The original vertex-edge graphs are the Cayley graphs of those reflection groups (chambers are the dual faces and adjacency is crossing a chamber side). In a cyclically indexed Coxeter presentation, adjacent generators have product order \(m\) and opposite/nonadjacent generators have product order infinity. The parameters \((k,m)\) are \((q,2)\) and \((4,3)\), respectively. See \cite[Theorem 6.4.3]{davis}; these growth series are also instances of known regular-tessellation series \cite{bartholdi}. We include a short derivation to isolate the group-theoretic input.

Write \(\ell(w)\) for Coxeter length and \(D(w)=\{i:\ell(s_iw)<\ell(w)\}\) for the left descent set. Let
\[
 \mathcal S(z)=\sum_{w\in W}z^{\ell(w)},\qquad
 P_m(z)=1+2z+\cdots+2z^{m-1}+z^m.
\]
By the standard parabolic factorization (with left cosets or right cosets under inversion) \cite[Section 2.4]{bjorner}, the subseries for \(i\in D(w)\) is \(z\mathcal S(z)/(1+z)\). For an adjacent pair \(i,j\), the subseries with both descents is \(z^m\mathcal S(z)/P_m(z)\), since the corresponding dihedral factor must be its longest element. Nonadjacent descents cannot occur simultaneously: the factor in the infinite dihedral subgroup would have to have both descents, but each nonidentity element has a unique alternating reduced word with exactly one left descent. Every nonidentity element has a descent. No three pairwise adjacent vertices exist in the cyclic diagrams under consideration. Inclusion--exclusion gives
\begin{equation}\label{eq:growthie}
 1=\mathcal S(z)\left(1-\frac{kz}{1+z}+\frac{kz^m}{P_m(z)}\right).
\end{equation}
Simplification yields
\begin{equation}\label{eq:growthseries}
 \boxed{\mathcal S_{4,q}(z)=\frac{(1+z)^2}{1-(q-2)z+z^2}},\qquad
 \boxed{\mathcal S_{6,4}(z)=\frac{1+z+z^2}{1-3z+z^2}}.
\end{equation}
These Coxeter groups are used to compute the geometry of \(X\); the rotation-generated subgroup \(\bar\Gamma\) itself is not being identified with a reflection group.

\Needspace{8\baselineskip}
\subsection{All frame returns for \(\{4,q\}\)}
For \(p=4\) and \(k=q\), write \(R_n\) for the identity return times in \(\bar\Gamma\) with independent colours.
\begin{theorem}\label{thm:square}
Let \(q\ge5\) be an integer. With \(R_{-1}=R_0=0\), for every \(n\ge1\),
\begin{equation}\label{eq:R}
 \boxed{R_n=(q-2)R_{n-1}-R_{n-2}+q(2n-1).}
\end{equation}
In particular each \(R_n\) is a monic polynomial of degree \(n\) in \(q\) for \(n\ge1\).
The times grow exponentially with rate
\[
 \lim_{n\to\infty}R_n^{1/n}=\lambda_q
 =\frac{q-2+\sqrt{q(q-4)}}2.
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:incidence}, \eqref{eq:gens} and \eqref{eq:growthseries} give
\[
 \sum_{n\ge1}R_nz^n
 =\frac{qz(1+z)}{(1-z)^2(1-(q-2)z+z^2)}.
\]
Multiply by \(1-(q-2)z+z^2\) and compare coefficients, using
\([z^n]z(1+z)/(1-z)^2=2n-1\) for \(n\ge1\).
Monicity follows inductively from the recurrence. The generating function has a unique dominant simple pole at \(\lambda_q^{-1}<1\) with positive residue in the representation \(C/(1-\lambda_q z)\); all other poles are at \(1\) or \(\lambda_q>1\). Therefore the stated growth rate follows.
\end{proof}

\section{Central double cover: \texorpdfstring{\(\SU(1,1)\)}{SU(1,1)}}\label{sec:cover}
Let \(\pi:\SU(1,1)\to\PSU(1,1)\) be the quotient by the central element \(z_c=-I\). Keep \(p=4\), \(k=q\ge5\).
Choose lifts \(r^{\sim},h^{\sim}\) of \(r,h\), where \((h^{\sim})^2=z_c\); write
\[
 A=r^{\sim}h^{\sim},\qquad B=(r^{\sim})^{-1}h^{\sim}.
\]
Choose the lift sign so that \(A^q=z_c\); this is possible since the projection is a primitive one-step rotation and either sign has the required \(q\)-th power for even \(q\). For odd \(q\) exactly one sign does. The conjugacy
\(h^{\sim}A^{-1}(h^{\sim})^{-1}=z_c B\) then gives
\[
 A^q=z_c,\qquad B^q=z_c^{q-1}.
\]
Let \(\Gamma=\langle A,B\rangle\). Since \(z_c\in\Gamma\) and the image is \(\bar\Gamma\), this subgroup is the full preimage of \(\bar\Gamma\). In particular it is discrete and infinite. Its colours are independent on \(g\) and \(z_cg\).

\begin{theorem}[Parity correction]\label{thm:lift}
For the specified lifts, let \(S_n\) be the \(n\)-th identity return time in \(\Gamma\), starting from the all-white field. For every \(q\ge5\) and \(n\ge1\),
\begin{equation}\label{eq:lift}
 \boxed{S_n=2R_n-q\,\ind{q\text{ odd and }n\text{ even}}.}
\end{equation}
Both walks are recurrent and their infinite read words are not eventually periodic.
\end{theorem}
\begin{proof}
When \(q\) is even, both cyclic subgroups have order \(2q\) and contain \(z_c\). The two incidence graphs have corresponding vertices, with every projected edge doubled upstairs. Graph distances are unchanged and each vertex degree doubles. Equation \eqref{eq:odo} proves \(S_n=2R_n\).

When \(q\) is odd, the \(A\)-rotation has order \(2q\) and the \(B\)-rotation has order \(q\). Each projected \(A\)-vertex has a single lift of degree \(2q\); each projected \(B\)-vertex has two lifts of degree \(q\). The two lifts of a \(B\)-vertex have exactly the same set of adjacent \(A\)-vertices; each projected edge is lifted once to each copy. Starting from the distinguished \(A\)-vertex, each lifted vertex has exactly its projected distance: every projected path can be lifted, with either choice of terminal \(B\)-copy. Thus for odd \(n\) the weighted sum doubles.

Starting from one distinguished \(B\)-copy, all distances still coincide with projected distances, except for the other copy of the same \(B\)-vertex. That copy has distance two rather than zero (via a common \(A\)-neighbour). For even \(n\ge2\), its height in \eqref{eq:Ln} is exactly one less than the projected height. Its degree is \(q\), so the sum is \(2R_n-q\). The remaining assertions follow from Theorem~\ref{thm:odo} and Corollary~\ref{cor:nonperiod}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.95, every node/.style={font=\small}, Avert/.style={circle,draw=blue!60!black,fill=blue!8,minimum size=7mm}, Bvert/.style={rectangle,draw=orange!80!black,fill=orange!10,minimum size=7mm}]
\node[Avert] (a) at (0,1) {$a$}; \node[Avert] (b) at (0,-1) {$a'$};
\node[Bvert] (c) at (2,0) {$b$};
\draw[thick] (a)--(c) (b)--(c);
\node at (1,-1.7) {projected};
\draw[->,thick] (3,0)--(4,0);
\node[Avert] (d) at (5,1) {$a$}; \node[Avert] (e) at (5,-1) {$a'$};
\node[Bvert] (f) at (7,1) {$b_+$}; \node[Bvert] (g) at (7,-1) {$b_-$};
\draw[thick] (d)--(f) (d)--(g) (e)--(f) (e)--(g);
\node at (6,-1.7) {odd \(q\): split \(B\)-vertex};
\end{tikzpicture}
\caption{Local incidence geometry in the odd-\(q\) central cover. Only two of the \(q\) neighbours of a projected \(B\)-vertex are drawn. The two copies are at distance two; all other relevant distances lift unchanged. This accounts for the exact \(-q\) correction.}
\label{fig:cover}
\end{figure}

\begin{table}[htbp]
\centering
\caption{The first six \(\PSU(1,1)\) frame return polynomials for the square incidence graph. The \(\SU(1,1)\) values follow from \eqref{eq:lift}.}
\label{tab:polys}
\begin{tabular}{cl}
\toprule
\(n\) & \(R_n\)\\
\midrule
1 & \(q\)\\
2 & \(q^2+q\)\\
3 & \(q^3-q^2+2q\)\\
4 & \(q^4-3q^3+3q^2+2q\)\\
5 & \(q^5-5q^4+8q^3-3q^2+3q\)\\
6 & \(q^6-7q^5+17q^4-16q^3+6q^2+3q\)\\
\bottomrule
\end{tabular}
\end{table}

\section{Vertex-frame returns and Fibonacci numbers}\label{sec:fib}
\subsection{The frame and position observables}
Now take the original regular \(\{4,6\}\) tessellation. Let \(r\) be a one-step rotation of order six about a reference vertex and \(h\) a half-turn about the midpoint of an adjacent original edge. In the dual \(\{6,4\}\) graph these are the face rotation and an edge-midpoint half-turn. Set \(A_0=r^{-1}h\) and \(B_0=rh\) in \(\PSU(1,1)\), exchanging the labels of \eqref{eq:ab}. By Lemma~\ref{lem:incidence} the incidence graph is the dual \(\{6,4\}\) graph. The label exchange does not affect its growth series.

The position of a frame \(g\) is the image of the original reference vertex under \(g\), namely the centre of the corresponding dual hexagon. The stabilizer of that centre in \(\Delta\) is \(\langle r\rangle\), and its intersection with the type-preserving subgroup \(\bar\Gamma\) is \(\langle r^2\rangle\). Hence the initial geometric position corresponds to exactly three edges of the dual reference hexagon: the distinguished edge and its two images under rotations by \(\pm 2\pi/3\). A return to that position need not be a return to the initial frame.

Write \(F_n\) for identity-frame returns. By \eqref{eq:gens} and \eqref{eq:growthseries},
\[
 \sum_{n\ge1}F_n z^n
 =\frac{4z(1+z+z^2)}{(1-z)(1-z^2)(1-3z+z^2)}.
\]
Thus, with \(F_{-1}=F_0=0\), we obtain for every \(n\ge1\)
\begin{equation}\label{eq:F}
 \boxed{F_n=3F_{n-1}-F_{n-2}+6n-3-(-1)^n.}
\end{equation}
In particular \(F_1=4,F_2=20,F_3=72\). The dominant exponential factor is \((3+\sqrt5)/2\). We now determine every additional position return inside the frame-return intervals.

\Needspace{10\baselineskip}
\begin{theorem}[Intermediate position returns]\label{thm:fib}
Let \(\Fib_0=0,\Fib_1=1\) and \(\Fib_{j+2}=\Fib_{j+1}+\Fib_j\).
There are no intermediate position returns in \((F_0,F_1)\), and exactly one, at time \(8\), in \((F_1,F_2)\). For every \(n\ge3\), exactly two position returns occur strictly between \(F_{n-1}\) and \(F_n\), at times
\begin{align}
 F_{n-1}+8\Fib_{2n-3}-4,\label{eq:mid1}\\
 F_{n-1}+4\Fib_{2n-1}-4.\label{eq:mid2}
\end{align}
Within one such interval both returns visit the same nonidentity frame.
\end{theorem}
We develop the proof in three steps to control the temporal order, not merely the total number of visits.
\subsection{Active vertices and the order of one excursion}
Here an excursion means the interval from the \((n-1)\)-st to the \(n\)-th return, including its first departure and excluding the next departure at its end. Put \(c=c_n\), \(c'=c_{n-1}\), and for \(n=1\) set \(c'=c_B\), \(L_0=0\). A direct comparison of the heights yields
\begin{equation}\label{eq:active}
 L_n(v)-L_{n-1}(v)=
 \ind{d_X(v,c)<d_X(v,c'),\ d_X(v,c)\le n-1}.
\end{equation}
Call vertices satisfying the condition active. Their geodesics towards \(c\) stay active: if a point along a shortest path were closer to \(c'\), so would the final vertex be, by the triangle inequality and bipartite distance parity. Equation \eqref{eq:split} implies that each active vertex rotates through all its incident edges once during the excursion; inactive vertices do not rotate. For an edge with two active endpoints, the final departure of the excursion uses the nearer endpoint to \(c\), as in the last-exit argument in Theorem~\ref{thm:odo}. Thus its first departure in this interval uses the farther endpoint.

\begin{lemma}[Ordered excursion recursion]\label{lem:dfs}
On the simple incidence graph \(\{6,4\}\), the excursion is an ordered depth-first traversal of the distance-increasing directed acyclic graph on active vertices, using the local cyclic orders. Start at \(c\) entering via \(e_1\). For a newly reached active vertex \(v\), process incident edges once in cyclic order starting at the entry edge. At an edge to a farther, as yet unexplored active vertex \(w\), recursively complete \(w\)'s exploration before making the rotation about \(v\). After that (or if no such child exists), make one rotation at \(v\).
\end{lemma}
\begin{proof}
The construction terminates because each recursive call increases distance, up to the finite radius \(n-1\), and vertices are explored only once. For an edge with only one active endpoint, that endpoint's planned single rotation is legal by the difference of the two exact stacks at the start and finish of the interval. For an edge with two active endpoints, the required order is the farther rotation followed by the nearer rotation. If the current vertex is nearer, a previously unexplored farther endpoint is explored recursively, or an already explored one has made its required rotation. If the current vertex is farther, a nearer endpoint cannot already have rotated at this shared edge: doing so in the constructed recursion would have first initiated the farther vertex's exploration if it was not yet explored. During that vertex's active call, a nearer ancestor cannot resume until the call returns; other nearer vertices cannot be discovered within the farther call, which only increases distance. Thus the order is legal in all cases. At each recursive call the full rotation cycle returns to its entry edge, so the entire sequence is an actual walk with the prescribed stack order. All active vertices are reached, because every one admits a shortest path of active vertices from \(c\). The unique deterministic walk must agree with the constructed sequence, whose total length is the excursion length given by \eqref{eq:odo}.
\end{proof}

Consequently a vertex is visited initially via the first available shortest path in the exploration order. In particular the first branch includes every active vertex admitting a geodesic whose first label is the first child label, even when that vertex also admits a different geodesic.

\subsection{The distinguished hexagon and the two branch sizes}
Use the Coxeter system of the dual square chamber with angles \(\pi/3\) introduced in Section~\ref{sec:hyper}. Number its four reflecting sides \(s_0,s_1,s_2,s_3\) cyclically. Its chamber graph has vertices \(w\in W\) and right edges \(w\leftrightarrow ws_i\). Choose the current centre \(c=1\) and the old centre \(c'=s_0\). At adjacent chambers the physical orientation of the side labels is reversed by reflection; the ant's two rotation types also have opposite physical sense. The local cyclic order in these labels is therefore the same at every vertex, which we take as \(0,1,2,3,0\). For either parity of \(n\), the reference hexagon may be labelled so that the first rotation of \(e_1\) from \(c\) enters the hexagon in that cyclic sense.

In Figure~\ref{fig:hex}, index its six edges by \(E_0,\ldots,E_5\), with \(E_0=e_1\). They join, in sequence, the vertices
\[
 1,\quad s_1,\quad s_1s_0,\quad s_1s_0s_1=s_0s_1s_0,
 \quad s_0s_1,\quad s_0,
\]
where \(E_1\) joins \(1\) to \(s_1\), \(E_2\) joins \(s_1\) to \(s_1s_0\), and so on until \(E_0\) joins \(s_0\) back to \(1\). The initial-position edges are \(E_0,E_2,E_4\). Both endpoints of \(E_4\) are closer to \(c'\), hence inactive; both endpoints of \(E_2\) are closer to \(c\), at distances one and two. They are both active for \(n\ge3\), only \(s_1\) is active for \(n=2\), and neither is active for \(n=1\). Since a visit to an edge strictly inside the excursion must be followed by a departure from it, \eqref{eq:active} counts exactly the possible intermediate visits: two, one, or zero, respectively. We now compute their times.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.15, every node/.style={font=\small}]
\coordinate (v0) at (0,1.75); \coordinate (v1) at (1.52,.875);
\coordinate (v2) at (1.52,-.875); \coordinate (v3) at (0,-1.75);
\coordinate (v4) at (-1.52,-.875); \coordinate (v5) at (-1.52,.875);
\draw[line width=1.2pt,blue!75!black] (v5)--node[above left] {$E_0$} (v0);
\draw[thick] (v0)--node[above right] {$E_1$} (v1);
\draw[line width=1.4pt,blue!75!black] (v1)--node[right] {$E_2$} (v2);
\draw[thick] (v2)--node[below right] {$E_3$} (v3);
\draw[line width=1.4pt,gray,dashed] (v3)--node[below left,black] {$E_4$} (v4);
\draw[thick,gray] (v4)--node[left,black] {$E_5$} (v5);
\foreach \v in {v0,v1,v2}{\fill[blue!75!black] (\v) circle (2.3pt);}
\foreach \v in {v3,v4,v5}{\fill[gray] (\v) circle (2.3pt);}
\node[above] at (v0) {$1=c$};
\node[right] at (v1) {$s_1$};
\node[right] at (v2) {$s_1s_0$};
\node[below] at (v3) {$s_1s_0s_1$};
\node[left] at (v4) {$s_0s_1$};
\node[left] at (v5) {$s_0=c'$};
\node[align=center,text=blue!65!black] at (0,.2) {original\\position};
\end{tikzpicture}
\caption{Combinatorial reference hexagon in the \(\{6,4\}\) incidence graph. Thick marked edges correspond to the three frames at the original geometric position. For \(n\ge3\) the endpoints of \(E_2\) are active, whereas the endpoints of \(E_4\) are inactive. The picture is a combinatorial schematic, not a hyperbolic metric drawing.}
\label{fig:hex}
\end{figure}

The depth-first recursion first explores the branch through \(s_1\). At \(s_1\) the new child labels are processed in order \(2,3,0\) after entering through label 1. The edge \(E_2\), labelled 0 there, is the last child edge. For \(n\ge3\), its farther endpoint \(s_1s_0\) is reached for the first time via this edge, since it has a unique reduced word of length two. Let \(N_1(n)\) be the number of active vertices first explored through the first branch \(s_1\); let \(N_{10}(n)\) be the number first explored through its last child \(s_1s_0\). The second arrival at \(E_2\) occurs after completing that last child's whole subtree and just before making the final rotation at \(s_1\). There was one initial rotation at \(c\), and the whole \(s_1\)-subtree requires \(4N_1(n)\) rotations, of which exactly one remains at the second arrival. The relative arrival times are therefore
\begin{equation}\label{eq:branchtimes}
 E_n=4N_1(n),\qquad D_n=4N_1(n)-4N_{10}(n).
\end{equation}
For \(n=2\) the same count with just the active \(s_1\) gives its single arrival at offset four, hence absolute time eight.

\subsection{Coxeter descent enumeration}
We determine the sizes of the two branches without computing the excursion. For \(w\in W\), write the left descent set as in Section~\ref{sec:hyper}. Since distance from \(s_0\) is \(\ell(s_0w)\), the active condition at radius \(n-1\) is
\[
 0\notin D(w),\qquad \ell(w)\le n-1.
\]
A shortest path starting with label 1 exists if and only if \(1\in D(w)\). All shortest paths to an active vertex lie in the active region. Because label 1 is the first exploration branch, all active vertices with \(1\in D(w)\) are assigned to this branch. Its length-generating series is thus
\begin{equation}\label{eq:G1}
 G_1(z)=\mathcal S_{6,4}(z)
 \left(\frac{z}{1+z}-\frac{z^3}{P_3(z)}\right)
 =\frac{z}{1-3z+z^2}.
\end{equation}
For the last child put \(w=s_1v\), with length additive. Of the shortest paths starting with 1, those using labels 2 or 3 next are explored before those using 0; the latter branch consists precisely of those \(w\) for which \(D(v)=\{0\}\) and \(0\notin D(w)\). Indeed the existence of a geodesic with a given next label is membership in \(D(v)\), and label 1 cannot be a descent of \(v\) because \(\ell(w)=\ell(v)+1\).

For the parabolic subgroup on \(J=\{0,1\}\), use the length-additive decomposition \(v=v_Ju\) with \(D(u)\cap J=\varnothing\). Since \(0\in D(v)\), \(1\notin D(v)\), the factor \(v_J\) is either \(s_0\) or \(s_0s_1\) in the order-six dihedral group. If it is \(s_0s_1\), left multiplication by \(s_1\) gives the longest element in that factor and hence \(0\in D(w)\), violating activity. If it is \(s_0\), then \(w=s_1s_0u\) has no left descent 0. This yields the candidate series \(z\mathcal S_{6,4}(z)/P_3(z)\) for \(v\).

There cannot be a simultaneous descent 2 and 0, because 2 and 0 are nonadjacent with infinite dihedral product order. We must exclude descent 3. All elements with descents 0 and 3 are in the above candidate class: their parabolic factor on \(\{0,3\}\) is the longest element, giving a reduced factorization \(v=s_0s_3s_0u'\). The descent 1 is excluded by descent 3, since 1 and 3 are nonadjacent. Also \(s_0v=s_3s_0u'\) has descent 3, hence cannot have descent 1; and it has no descent 0 since \(\ell(s_0v)=\ell(v)-1\). This says exactly that \(v_J=s_0\). The series to exclude is therefore \(z^3\mathcal S_{6,4}(z)/P_3(z)\). Multiplication by \(s_1\) increases length by one, so
\begin{equation}\label{eq:G10}
 \begin{split}
 G_{10}(z)
 &=z\left(\frac{z\mathcal S_{6,4}(z)}{P_3(z)}
          -\frac{z^3\mathcal S_{6,4}(z)}{P_3(z)}\right)\\
 &=\frac{z^2(1-z)}{1-3z+z^2}.
 \end{split}
\end{equation}
The coefficients in \eqref{eq:G1} are \(\Fib_{2d}\) at degree \(d\ge1\), and those in \eqref{eq:G10} are \(\Fib_{2d-3}\) at degree \(d\ge2\), by the even- and odd-index Fibonacci recurrences. Summing to radius \(n-1\) gives
\[
 N_1(n)=\Fib_{2n-1}-1,\qquad
 N_{10}(n)=\Fib_{2n-4}\quad(n\ge2).
\]
Substitution in \eqref{eq:branchtimes}, using
\(\Fib_{2n-1}-\Fib_{2n-4}=2\Fib_{2n-3}\), establishes \eqref{eq:mid1} and \eqref{eq:mid2}. The inactive \(E_4\) and the exact per-edge departure counts exclude any further strictly intermediate position returns. Both intermediate visits are to \(E_2\), not to two distinct frames. This completes the proof of Theorem~\ref{thm:fib}.

\Needspace{9\baselineskip}
\section{Realization in the continuous groups}\label{sec:continuous}
A discrete-group trajectory can also be realized by a set-valued colour field on the ambient Lie group, provided the neighbourhood used for flipping is sufficiently small. Let \(G\) be a metrizable topological group with a compatible left-invariant metric \(d\), and let \(\Gamma\) be a discrete subgroup. For \(g\in G\), define \(U_\varepsilon=\{u:d(1,u)<\varepsilon\}\). Start with an all-white field on \(G\); at state \(g_t\) read its colour, flip the colours on \(g_t U_\varepsilon\), and then move by \(A\) or \(B\) according to the old read colour.

\begin{proposition}\label{prop:discrete}
If \(A,B\in\Gamma\) generate \(\Gamma\), then there is \(\varepsilon_0>0\) such that for every \(0<\varepsilon<\varepsilon_0\) the continuous neighbourhood-flip trajectory agrees at every time with the independent-element-colour trajectory on \(\Gamma\).
\end{proposition}
\begin{proof}
By discreteness, some open ball \(U_{\varepsilon_0}\) intersects \(\Gamma\) only in \(1\). Thus for every \(g\in\Gamma\), \(gU_\varepsilon\cap\Gamma=\{g\}\). The actual state always lies in \(\Gamma\), and each flip changes the restricted field at exactly that state. Induction on time proves equality of the read words, states and restricted colour fields. The proof also works if the initial restriction has finite defects.
\end{proof}
This gives a continuous realization of all the discrete \(\SU(1,1)\) and \(\PSU(1,1)\) examples above using sufficiently small balls of any compatible left-invariant metric, including left-invariant Riemannian distances. It makes no claim of visiting all points of the Lie manifold; only the countable discrete subgroup is visited. If the subgroup is not discrete or the ball contains additional subgroup elements, the reduction need not hold.

\section{Exact-arithmetic checks and reproducibility}\label{sec:checks}
The proofs are independent of numerical tests. The supplementary Python package gives several complementary checks; all orbit and graph operations use exact integer or algebraic arithmetic rather than numerical matrix-distance tolerances.
\begin{itemize}
\item For \(q=5,\ldots,20\), both lifts and projections were tested, using signed Coxeter group operations. The 32 cases reach the sixth return for \(q\le7\), the fifth for \(8\le q\le10\), and the fourth otherwise. Across 2,210,604 steps and 146 returns, the autonomous colour walk agrees with formulas \eqref{eq:R}, \eqref{eq:lift} and with the per-edge odometer built separately by incidence-graph breadth-first search (2,210,691 cumulative nonzero edge counts). The group arithmetic is shared by these two computations, so this is not an independent verification of that representation.
\item An integer \(4\times4\) Tits representation of the square Coxeter group for \(\{6,4\}\) gives independent checks of the graph growth and the descent subseries. Breadth-first search to depth 10 visits 43,781 vertices. Ordered exploration checks 11 excursion intervals, and a separate edge-colour simulation verifies the first 10 frame returns (78,260 steps) and 27 positive position returns.
\item All 576 ordered pairs in the permutation group on four letters, including the identity and coincident generators, were tested through 12 returns each. Over 81,341 steps and 6,912 returns, every odometer coincides with \eqref{eq:odo}. This tests finite orbits and multigraph degeneracies as well as two distinct noncommuting generators.
\item For the finite-defect bound \eqref{eq:defectbound}, an independent integer incidence-graph implementation tests all 256 subsets of eight sites near the root edge of \(\{6,4\}\), including the root and nonadjacent sites, at return targets 2 and 4. All 512 cases satisfy the per-edge capped bound (40,448 steps and 27,776 cumulative nonzero edge counts).
\item A separate direct finite-permutation test, without group arithmetic or imports from the other verifiers, checks all 617 ordered permutation pairs on sets of cardinality 1 through 4, and 100 seeded random pairs on sets of cardinality 5 through 25. The test compares the two labelled departure counts at 8,604 all-white returns, and the capped multiplicities and time bounds at 30,966 return targets in 10,322 initial-defect cases, for 293,440 moves in total. It uses the orbit containing the starting state and includes singleton cycles, parallel arcs, and nonuniform degrees.
\item Finally a previously archived 66,500,000-step computation in the vertex-frame model agrees with the complete list of 17 frame returns and 48 positive position returns furnished by \eqref{eq:F}, Theorem~\ref{thm:fib}. In this comparison the old trajectory itself was not rerun; its archived exact return data are checked against the proven formulas.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Selected vertex-frame return times. The two intermediate times are the additional returns to the position after \(F_{n-1}\). All entries are exact integers from the analytic formulas; rows 18--20 are not claims of newly simulated trajectories.}
\label{tab:times}
\begin{tabular}{rrrr}
\toprule
\(n\)&first intermediate&second intermediate&\(F_n\)\\
\midrule
1&--&--&4\\
2&8&--&20\\
3&32&36&72\\
17&35,989,876&39,318,036&66,026,260\\
18&94,222,880&102,936,116&172,859,156\\
19&246,678,872&269,490,420&452,551,320\\
20&645,813,852&705,535,260&1,184,794,920\\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}
The incidence construction isolates the mechanism responsible for recurrence: a colour flip selects alternating rotations of an edge's two endpoints, and the final planned departure points towards the centre in a distance-layer sense. In particular the final-departure path always returns to the distinguished edge. The exact count is therefore independent of the detailed cyclic orders once the bipartite incidence graph is fixed. Temporal observables inside an excursion can depend on those orders, as the ordered traversal in Section~\ref{sec:fib} shows.

This distinction suggests two inverse problems. The complete frame-return sequence specifies weighted incidence-ball volumes at alternating centres, and in regular vertex-transitive graphs specifies the full sphere growth series. It does not specify a unique Cayley graph. In contrast, intermediate returns to a geometric quotient of the group can detect finer ordered branch counts. The central-cover correction in \eqref{eq:lift} is another concrete example of the influence of group structure on the dynamics.

Theorems~\ref{thm:odo} and \ref{thm:defect} are recurrence statements for independent colours and finite-order moves. They do not exclude escape for different colour-sharing rules, infinite-order generators, infinitely many initial defects, or arbitrary neighbourhood sizes in a nondiscrete subgroup. Exact return laws in the presence of finite defects remain open here, although recurrence and an upper bound have been proved. More generally, classifying the dynamical consequences of central extensions of higher order and other finite coset quotients would be natural extensions. A particularly different regime is that of a dense subgroup of a compact Lie group: the point-colour theorem continues to apply to the abstract subgroup for finite-order generators, but the fixed small-neighbourhood realization in Proposition~\ref{prop:discrete} is then unavailable.

\section{Conclusion}
An explicit coset-distance odometer yields all frame return times for a two-rotation ant with independent colours on a group. It connects the dynamics exactly to incidence-graph growth, implies global recurrence and nonperiodicity on infinite groups, and provides recurrence bounds robust to finite initial colour changes. In the hyperbolic examples the same general identity gives the complete \(\PSU(1,1)\) sequence, a parity correction for the double cover, and Fibonacci formulas for intermediate geometric returns. These conclusions are analytical consequences of the rotation-cycle geometry.

\Needspace{5\baselineskip}
\paragraph{Data and code.}
The source code, finite check outputs and previously archived return data used for comparison are available from the paper-specific repository
\url{https://github.com/daesaka/langton-two-rotation-ant-verification}.
The archive contains instructions and SHA-256 checksums. All checks in Section~\ref{sec:checks} are reproducible with the Python standard library. The mathematical proofs do not require the code.

\paragraph{Research status.}
This preprint was primarily generated with AI assistance. AI-assisted review checked the arguments, selected literature and exact-arithmetic tests, but independent human verification and comprehensive priority review have not yet been completed. No claim of being the first recurrence result for rotor walks is made.


\begin{thebibliography}{99}
\bibitem{langton} C. G. Langton, Studying artificial life with cellular automata, \emph{Physica D} \textbf{22} (1986), 120--149. \href{https://doi.org/10.1016/0167-2789(86)90237-X}{doi:10.1016/0167-2789(86)90237-X}.
\bibitem{gajardo} A. Gajardo, A. Moreira and E. Goles, Complexity of Langton's ant, \emph{Discrete Applied Mathematics} \textbf{117} (2002), 41--50.
\href{https://doi.org/10.1016/S0166-218X(00)00334-6}{doi:10.1016/S0166-218X(00)00334-6}.
\bibitem{symbolic} A. Gajardo, A symbolic projection of Langton's ant, \emph{Discrete Mathematics \& Theoretical Computer Science}, Proceedings AB, DMCS'03 (2003), 57--68. \href{https://doi.org/10.46298/dmtcs.2312}{doi:10.46298/dmtcs.2312}.
\bibitem{daesaka2026} T. daesaka, Neighborhood-flip ants on Lie groups: periodic highways, compact recurrence, and limits of inference, Hexagon preprint (2026), \href{https://hexagonmath.org/2612.13360v1}{hexagon:2612.13360v1}.
\bibitem{holroydpropp} A. E. Holroyd and J. Propp, Rotor walks and Markov chains, in \emph{Algorithmic Probability and Combinatorics}, Contemporary Mathematics \textbf{520}, AMS, 2010; \href{https://arxiv.org/abs/0904.4507}{arXiv:0904.4507}.
\bibitem{angelholroyd} O. Angel and A. E. Holroyd, Recurrent rotor-router configurations, \emph{Journal of Combinatorics} \textbf{3} (2012), 185--194; \href{https://arxiv.org/abs/1101.2484}{arXiv:1101.2484}.
\bibitem{range} L. Florescu, L. Levine and Y. Peres, The range of a rotor walk, \emph{American Mathematical Monthly} \textbf{123} (2016), 627--642; \href{https://arxiv.org/abs/1408.5533}{arXiv:1408.5533}.
\bibitem{bartholdi} L. Bartholdi and T. G. Ceccherini-Silberstein, Growth series and random walks on some hyperbolic graphs, \emph{Monatshefte f\"ur Mathematik} \textbf{136} (2002), 181--202. \href{https://arxiv.org/abs/math/0109069}{arXiv:math/0109069}.
\bibitem{davis} M. W. Davis, \emph{The Geometry and Topology of Coxeter Groups}, 2nd ed., Springer, 2025, Chapter 6. \href{https://doi.org/10.1007/978-3-031-91303-7}{doi:10.1007/978-3-031-91303-7}.
\bibitem{bjorner} A. Bj\"orner and F. Brenti, \emph{Combinatorics of Coxeter Groups}, Springer, 2005, Section 2.4. \href{https://doi.org/10.1007/3-540-27596-7}{doi:10.1007/3-540-27596-7}.
\end{thebibliography}
\end{document}